\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sharp stability of subgroup containment probabilities}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Identifiability and Sharp Stability of Subgroup Containment Probabilities in Finite Groups},
  pdfkeywords={finite groups, subgroup containment, mixture models, identifiability, conditional generation}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\Out}{\operatorname{Out}}

\newcommand{\Soc}{\operatorname{Soc}}
\newcommand{\Core}{\operatorname{core}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\GG}{\mathcal G}
\newcommand{\bmu}{\mu_{\mathrm{ar}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Identifiability and Sharp Stability of Subgroup\\ Containment Probabilities in Finite Groups}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Choose a subgroup of a finite group $G$ according to an unknown law, then draw $t$ independent uniform elements of that subgroup. We ask when the distribution of the resulting tuple determines the probability that the subgroup lies in a prescribed $U<G$. Whenever this probability is identifiable, it has an unbiased estimator from one tuple taking values in $[-1,1]$. We determine the optimal stability constant for each target. If $p$ is the smallest prime dividing the order of the permutation group induced by $G$ on $G/U$, the exact Lipschitz constant in total variation is $(1-p^{-t})^{-1}$. The estimator equals one on $U^t$ and has absolute value at most $(p^t-1)^{-1}$ elsewhere. We characterize equality in both the score and total variation bounds. For independent batches, the exact minimax squared error reduces to that of a binomial proportion restricted to $[0,1-p^{-t}]$. The proof uses identifiability to control the number of isomorphic minimal normal subgroups that can obstruct generation.
\end{abstract}

\noindent\textbf{Keywords.} Subgroup containment, grouped samples, identifiability, M\"obius inversion, conditional generation, total variation.

\section{One functional of a subgroup distribution}\label{sec:main}

Let $G$ be a known finite group. Draw a hidden subgroup $C$ with law $\pi$ on the set of all subgroups of $G$. Conditional on $C$, draw $t\ge1$ independent uniform elements $X_1,\dots,X_t$ of $C$, with replacement. The observations are the labelled group elements themselves. All $t$ entries in one batch share the same $C$. Write $K(x)=\gen{x_1,\ldots,x_t}$ for the subgroup generated by a tuple $x$. The law of the ordered tuple $X$ is
\[
                  P_t^\pi(x)=\sum_{C\ge K(x)}\frac{\pi(C)}{|C|^t}.
\]
For a fixed $U\le G$, our parameter is
\[
                       \theta_U(\pi)=\Pr_\pi(C\le U).
\]
For instance, if $G$ acts on a finite set and $U$ is the stabilizer of a point, this is the probability that every element of the hidden subgroup fixes that point.

Call $\theta_U$ \emph{identifiable at length $t$} if $P_t^\pi=P_t^{\pi'}$ implies $\theta_U(\pi)=\theta_U(\pi')$ for all $\pi,\pi'$. No restrictions are placed on their supports. In a finite experiment, identifiability of a linear functional implies that it has an unbiased estimator. The size of that estimator is a separate question.

Consider one draw in a cyclic group of order $n>1$. The whole mixing law is identifiable by inversion on the divisors of $n$. To estimate $\Pr_\pi(C=G)$ without bias, a statistic averaged over elements generating the same subgroup must vanish on every nongenerator and equal $n/\varphi(n)$ on generators. This quantity is unbounded as $n$ runs through products of the first several primes. This example concerns the event $G\le C$. The family of events $C\le U$ admits a uniform bound whenever the chosen event is identifiable.

\subsection{The sharp bound}
For every proper target $U<G$ define
\begin{equation}\label{eq:prime}
 V=\Core_G(U)=\bigcap_{g\in G}gUg^{-1},\qquad
 p=\min\{q\text{ prime}:q\mid |G/V|\},\qquad b=\frac{1}{p^t-1}.
\end{equation}
The quotient $G/V$ acts faithfully on the left cosets of $U$. For a signed measure of total mass zero write $\|\Delta\|_{\TV}=\tfrac12\sum_x|\Delta(x)|$.

\begin{theorem}[Sharp stability]\label{thm:main}
Suppose $U<G$ and $\theta_U$ is identifiable at length $t\ge1$. There is a unique function $w$ on the subgroups generated by at most $t$ elements for which
\[
               \E_\pi w(K(X))=\theta_U(\pi)\qquad\text{for every }\pi.
\]
Its values satisfy
\begin{equation}\label{eq:main}
 w(K)=1\quad(K\le U),\qquad |w(K)|\le b\quad(K\nleq U).
\end{equation}
For a $t$-generated $K\nleq U$ put $A=K\cap U$. The equality cases are
\begin{align}
 w(K)=-b &\quad\Longleftrightarrow\quad [K:A]=p,\label{eq:negative}\\
 w(K)= b &\quad\Longleftrightarrow\quad p=t=2,\quad A\trianglelefteq K,\quad K/A\cong C_2\times C_2. \label{eq:positive}
\end{align}
In particular,
\begin{equation}\label{eq:lip}
 \sup_{P_t^\pi\ne P_t^{\pi'}}
 \frac{|\theta_U(\pi)-\theta_U(\pi')|}{\|P_t^\pi-P_t^{\pi'}\|_{\TV}}
       =1+b=\frac{1}{1-p^{-t}} .
\end{equation}
Two point masses on subgroups attain this supremum. More generally, for distinct observation laws order the pair so that $\theta_U(\pi)\ge\theta_U(\pi')$. The ratio in~\eqref{eq:lip} is optimal if and only if the positive part of $P_t^\pi-P_t^{\pi'}$ is supported on $U^t$ and its negative part on tuples $x$ with $[K(x):K(x)\cap U]=p$.
\end{theorem}

For $U=G$ the constant statistic one suffices and the optimal Lipschitz constant is zero. Let $a(G,U)$ be the least identifiable length and let $a_{\mathrm{bd}}(G,U)$ be the least length admitting an unbiased statistic in $[-1,1]$. Here the empty batch is allowed, and identifies only constant functionals. A sufficiently large batch identifies the whole law by Proposition~\ref{prop:inv}. Since an unbiased statistic implies identifiability, Theorem~\ref{thm:main} gives
\begin{equation}\label{eq:threshold}
                        a(G,U)=a_{\mathrm{bd}}(G,U)
\end{equation}
for every pair. At each fixed positive length, the optimal uniform constant in~\eqref{eq:lip} is $2^t/(2^t-1)$. It is attained already for the trivial subgroup in $C_2$.

\begin{example}[A point stabilizer]\label{ex:s3}
Take $G=S_3$ and $U=\gen{(12)}$. For $t=1$, put mass $1/3$ on the trivial group and $2/3$ on $G$. Alternatively put $2/9$ on each of the three subgroups of order two and $1/3$ on $A_3$. Both laws put probability $4/9$ on seeing the identity and $1/9$ on each other element. The containment probabilities are $1/3$ and $2/9$.

At $t=2$ all subgroups are generated by at most two elements. The table lists generating-pair counts and the scores from~\eqref{eq:score}. The column for other order-two subgroups applies to each separately.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
$K$ & $1$ & $U$ & other $C_2$ & $A_3$ & $S_3$\\
\midrule
$h_2(K)$ & 1 & 3 & 3 & 8 & 18\\
$w(K)$ & 1 & 1 & $-1/3$ & $-1/8$ & $-1/18$\\
\bottomrule
\end{tabular}
\end{center}
For example, the proper subgroups contribute $1+3-2-1=1$ to the sum of the scores over $G^2$. The $18$ generating pairs must cancel this contribution, giving $w(S_3)=-1/18$.

Here $[G:U]=3$ but $V=1$ and $p=2$. The sharp constant is $4/3$. Using the smallest prime divisor of the index would give the false upper bound $9/8$.
\end{example}

\subsection{Context and proof strategy}

Grouped observations are a standard way to learn a mixture. Vandermeulen and Scott~\cite{VS} study identification of the mixing components with several observations from one component at a time. Chen, De and Vijayaraghavan~\cite{CDV} study learning a mixture of two uniform subspace distributions over a finite field. Here the component family is known, and we ask about one linear functional even when the complete mixing law is undetermined. The distinction between existence and size of unbiased inverse weights also occurs in population recovery~\cite{PSW}.

One special case makes the connection explicit. Restrict $C$ to coordinate subspaces of $\F_p^d$ and take $U=1$ (the zero subspace). An active coordinate is missed in all $t$ draws with probability $\rho=p^{-t}$, independently across active coordinates. Inactive coordinates never appear. This is the one-sided noise model of population recovery~\cite{FO}. If $j$ coordinates appear, $(-\rho/(1-\rho))^j$ estimates the mass at the zero subspace without bias, by the binomial theorem. This argument uses a restriction on the hidden law. Theorem~\ref{thm:main} allows all subgroups, including nonnormal ones, whenever the target is identifiable.

Hall's enumeration of generating tuples~\cite{Hall} provides the group-theoretic form of the standard row-space test for estimability. Section~\ref{sec:inv} gives that test and the estimator. A direct bound on its alternating sum is difficult. Instead we condition on generation modulo a minimal normal subgroup $N$. The resulting identity compares the coefficient at the whole group with those at proper subgroups. For the sharp bound, we keep track separately of the probability that all lifts lie in the target.

The relevant estimates for generation are related to the theory of crowns and probabilistic zeta functions~\cite{DL,Luc,LT}. We use results on primitive groups that rely on the classification of finite simple groups. The specific link with the observation problem is that identifiability limits the multiplicity of certain simple factors. Section~\ref{sec:gen} proves a conditional generation bound using this restriction. Section~\ref{sec:proof} proves Theorem~\ref{thm:main}, including the equality cases. Section~\ref{sec:risk} shows that a two-subgroup family has the same minimax risk as the full model for estimating $\theta_U$.

\section{Inversion and conditioning}\label{sec:inv}
For a subgroup $K$ let $\GG_t(K)$ be the set of tuples generating $K$, and $h_t(K)=|\GG_t(K)|$. Say that $K$ is $t$-generated when $h_t(K)>0$. The M\"obius function $\mu$ of the subgroup lattice is defined by $\mu(J,J)=1$ and $\sum_{J\le D\le K}\mu(J,D)=0$ for $J<K$. For a real function $f$ on the subgroups set
\[
 T_{t,f}(K)=\sum_{J\le K}\mu(J,K)|J|^t f(J).
\]
In particular $h_t(K)=T_{t,1}(K)$, since $|K|^t=\sum_{J\le K}h_t(J)$.

\begin{proposition}[Identification test]\label{prop:inv}
The mean $\E_\pi f(C)$ is identifiable if and only if $T_{t,f}(K)=0$ whenever $h_t(K)=0$. When identifiable it has the unique unbiased estimator depending only on $K(X)$ given by
\begin{equation}\label{eq:score}
                     w_f(K)=T_{t,f}(K)/h_t(K)\qquad (h_t(K)>0).
\end{equation}
This estimator has minimum variance among unbiased one-batch estimators at every $\pi$. The complete mixing law is identifiable exactly when every subgroup is $t$-generated.
\end{proposition}
\begin{proof}
Let $M$ be the matrix with column $C$ equal to the law of the tuple drawn from $C$. Its columns sum to one. Every nonzero $v\in\ker M$ has total mass zero, so normalizing its positive and negative parts gives two mixing laws with identical observations. Identifiability is therefore equivalent to $f$ annihilating $\ker M$, or $f$ belonging to the row space of $M$. The coefficients of such a row combination give an unbiased statistic.

For every tuple generating $K$ the likelihood under $C$ is $|C|^{-t}\ind_{\{K\le C\}}$. Averaging a statistic over each $\GG_t(K)$ preserves unbiasedness and cannot increase variance. The equations for the resulting values at the point masses on $C$ are
\begin{equation}\label{eq:tri}
             \sum_{\substack{K\le C\\h_t(K)>0}} h_t(K)w_f(K)=|C|^t f(C).
\end{equation}
M\"obius inversion gives the criterion and uniqueness, and summation gives sufficiency. After deleting repeated rows, the matrix has one row per $t$-generated subgroup. On the columns indexed by those same subgroups the matrix is triangular in order of size, with nonzero diagonal. This proves the last assertion.
\end{proof}

\paragraph{A certificate of failure.}
If $h_t(K)=0$ but $T_{t,f}(K)\ne0$, put $v(J)=\mu(J,K)|J|^t$ for $J\le K$ and zero elsewhere. For each tuple $x$,
\[
 (Mv)(x)=\sum_{K(x)\le J\le K}\mu(J,K)=\ind_{\{K(x)=K\}}=0 .
\]
The sum is empty if $K(x)\nleq K$. Since $f^\top v=T_{t,f}(K)\ne0$, normalizing the two parts of $v$ gives an explicit indistinguishable pair. Taking $K=S_3$ and $t=1$ gives the pair in Example~\ref{ex:s3}.

On $G=C_2^r$, a hyperplane $U$ has identifiable containment probability at $t=1$. The statistic is $1$ on $U$ and $-1$ off $U$, because any subgroup not contained in $U$ has half its elements in $U$. Identifying the whole law takes $r$ observations per batch.

We now specialize to $f(C)=\ind_{\{C\le U\}}$ and write $w=w_f$. When we change the ambient group or the target, $w$ refers to the indicated pair. Equation~\eqref{eq:tri} gives $w(K)=1$ for $K\le U$ whenever the coefficient is defined. No normality assumption on a target is needed.

\begin{lemma}[Restriction and quotient]\label{lem:pass}
If $(G,U)$ is identifiable at $t$, then so is $(H,H\cap U)$ for every $H\le G$, with the same coefficients on $t$-generated subgroups of $H$. If $D\trianglelefteq G$ and $D\le U$, identifiability is equivalent for $(G,U)$ and $(G/D,U/D)$. The corresponding coefficients satisfy
\[
                    w(K)=\overline w(KD/D).
\]
\end{lemma}
\begin{proof}
Restriction of the statistic gives the first claim by uniqueness. To pass to $G/D$, independently lift each entry uniformly within its coset and average the original statistic. Given a uniform sample from a quotient subgroup, this produces a uniform sample from its full preimage. Conversely, for every $C\le G$, projection sends a uniform sample from $C$ to a uniform sample from $CD/D$. Containment in $U$ is equivalent to containment of the image in $U/D$. The projected statistic is a function of $K(X)$, so uniqueness gives the formula.
\end{proof}

\begin{lemma}[Conditioning on generation of a quotient]\label{lem:condition}
Let $(K,A)$ be identifiable at $t$, with $K$ itself $t$-generated. Suppose $N\trianglelefteq K$ and $N\nleq A$. Draw a uniform tuple in $K^t$, write $D=K(X)$ and condition on $DN=K$. Put
\[
 P=P_{K,N}(t)=\Pr(D=K\mid DN=K),\qquad
 r=\Pr(D\le A\mid DN=K).
\]
Then
\begin{equation}\label{eq:pr}
 P=\frac{h_t(K)}{|N|^t h_t(K/N)},\qquad
 r=\begin{cases}[K:A]^{-t}& AN=K,\\0& AN<K,\end{cases}
 \qquad \E[w(D)\mid DN=K]=0 .
\end{equation}
If $|w(D)|\le b$ for all proper $t$-generated $D\nleq A$, where $0<b\le1$, then
\begin{equation}\label{eq:contract}
             P|w(K)|\le b(1-P)+(1-b)r .
\end{equation}
\end{lemma}
\begin{proof}
Each generating tuple of $K/N$ has $|N|^t$ lifts. If $AN=K$, exactly $|A\cap N|^t$ of these belong to $A^t$, proving both probability formulas. For every $N\le L\le K$ the sum of the statistic over $L^t$ vanishes by unbiasedness, since $L\nleq A$. Partition $L^t$ according to the subgroup $DN$ of $L$. Subtraction in increasing order of $|L|$ shows that the sum over each part vanishes. Taking $L=K$ proves the conditional identity. Separate $D=K$ from the remaining terms. The score is one on $D\le A$ and is bounded in absolute value by $b$ on all other proper subgroups that occur. This gives~\eqref{eq:contract}.
\end{proof}

For $b=1/(p^t-1)$ the inequality sufficient to propagate the bound to $K$ is precisely
\begin{equation}\label{eq:goal}
                           2P-1\ \ge\ (p^t-2)r .
\end{equation}
A strict inequality in~\eqref{eq:goal} yields $|w(K)|<b$. When $AN<K$, the term $r$ vanishes and a generation probability of $1/2$ suffices. When $AN=K$, tuples in $A^t$ carry score one and we need a margin above $1/2$ if $p^t>2$. Section~\ref{sec:gen} supplies the generation estimate for groups without abelian minimal normal subgroups. For soluble groups one can proceed directly to Section~\ref{sec:proof}, since every nontrivial soluble group has an abelian minimal normal subgroup.

\section{The nonabelian generation bound}\label{sec:gen}

In this section $K\ne1$ is finite, all its minimal normal subgroups are nonabelian, and $A<K$ is core-free, meaning $\Core_K(A)=1$. We first isolate the restriction imposed by identifiability. It only needs to be applied to copies of the same simple group.

\begin{lemma}[Disjoint subgroups]\label{lem:disjoint}
Let $S$ be a nonabelian finite simple group and $\ell$ any prime dividing its order. If $B\le S^m$ contains none of the coordinate factors, then $S^m$ has a subgroup $E\cong C_\ell^m$ with $E\cap B=1$.
\end{lemma}
\begin{proof}
Start with the trivial group for $m=0$. By induction choose $E'\cong C_\ell^{m-1}$ in the first $m-1$ factors disjoint from $B\cap S^{m-1}$. The projection of $B\cap(E'\times S)$ to the last factor is injective. If it were onto, the intersection would be the graph of a homomorphism $S\to E'$. This map is trivial since $S$ is perfect, contrary to the assumption on the last factor. The elements of order $\ell$ generate $S$, since they exist and generate a nontrivial normal subgroup. Choose such an element $x$ outside the projection. Then $E'\times\gen{x}$ has the required intersection.
\end{proof}

\begin{lemma}[Multiplicity forced by the observations]\label{lem:mult}
If $A<K$ is core-free and $(K,A)$ is identifiable at length $t$, then for every nonabelian simple group $S$ there are at most $t$ minimal normal subgroups of $K$ that are direct powers of $S$.
\end{lemma}
\begin{proof}
Distinct nonabelian minimal normal subgroups commute and form a direct product, since their centers are trivial. Each is a product of isomorphic simple groups permuted transitively by conjugation. From each of the $m$ minimal normal subgroups of the indicated type choose one simple factor not contained in $A$. This is possible by core-freeness. Apply Lemma~\ref{lem:disjoint} to the intersection of $A$ with their product.

For the resulting $E$ we have $E\cap A=1$. If $m>t$ then $h_t(E)=0$, whereas the transform for containment at $E$ is
\[
               \mu(1,E)=(-1)^m\ell^{\binom m2}\ne0.
\]
Indeed, the number of generating $j$-tuples in $E$ is $\prod_{i=0}^{m-1}(\ell^j-\ell^i)$ by counting full-rank matrices. By inversion it also equals $\sum_{J\le E}\mu(J,E)|J|^j$. These are polynomials in $\ell^j$ agreeing for all positive $j$, and comparison of constant terms proves the formula. This contradicts Proposition~\ref{prop:inv}.
\end{proof}

Write the socle, the product of all minimal normal subgroups, as
\begin{equation}\label{eq:soc}
 W=\Soc(K)=N_1\times\cdots\times N_a,\qquad N_i\cong S_i^{k_i}.
\end{equation}
Choose $k=k_1=\max_i k_i$ and put $N=N_1$, $S=S_1$, $s=|S|$ and $C_0=C_K(N)$. We next prove the bound needed when $r$ in~\eqref{eq:pr} is small.

\begin{proposition}[Conditional generation]\label{prop:gen}
In the setting of this section, suppose $K$ is $t$-generated and $(K,A)$ is identifiable at length $t\ge2$. With the choice of $N$ in~\eqref{eq:soc},
\begin{equation}\label{eq:prob}
 P_{K,N}(t)\ \ge\ \frac{53}{90}
       -\frac{(t-1)k|\Out(S)|}{s^{k(t-1)}}\ >\ \frac{317}{630}.
\end{equation}
If $C_0=1$, then $P_{K,N}(t)\ge53/90$.
\end{proposition}

\subsection{Two ways a lift can fail}

We give the details behind the correction term in~\eqref{eq:prob}. The separation of a quotient with a unique minimal normal subgroup from a correction for equivalent chief factors is classical. Detomi and Lucchini give the underlying crown factorization~\cite[Theorems~17 and~18]{DL}. See also~\cite[Eq.~(2.4) and Theorems~14 and~15]{DLp}. The automorphism count below is the one used for crown-based powers by Lucchini and Thakkar~\cite[proof of Proposition~6]{LT}. We work directly with the kernels of primitive actions so that Lemma~\ref{lem:mult} can be applied to actual subgroups of $K$.

Choose a uniform generating tuple in $K/N$ and lift its entries independently and uniformly to $K$. Given the chosen tuple, its lifts project to independent uniform lifts in $L=K/C_0$ of the induced generating tuple modulo $NC_0/C_0$. This holds because $N\cap C_0=1$, so projection maps $N$ bijectively onto its image $X$ in $L$. The subgroup $X$ is minimal normal in $L$ and has trivial centralizer, since $[g,N]\le C_0$ implies $[g,N]\le C_0\cap N=1$. Hence $X$ is the unique minimal normal subgroup of $L$.

We need a faithful primitive action of $L$, that is, a faithful transitive action with no nontrivial invariant partition. Choose a nonnormal Sylow subgroup $T$ of $X$, which exists since $X$ is not nilpotent. Conjugacy of Sylow subgroups gives $L=XN_L(T)$. A maximal subgroup containing the proper subgroup $N_L(T)$ cannot contain $X$ and so has trivial core. Its coset action has the required properties.

For a primitive group $L$ whose unique minimal normal subgroup $X$ is nonabelian, the probability of generating $L$ by random lifts of \emph{any fixed} generating $t$-tuple of $L/X$ is at least $53/90$ when $t\ge d(L)$, where $d(L)$ is the minimum number of generators. See~\cite[Lemma~5]{LT}, allowing all $t$ entries to vary, and the estimates in~\cite[Theorem~1.2]{DLR} and~\cite[Theorem~1.1]{MQR}. To see why fixing the tuple does not change the probability, count the lifts that generate $L$ by inversion. Their number is
\[
              \sum_{\substack{J\le L\\JX=L}}\mu(J,L)|J\cap X|^t .
\]
Indeed a subgroup $J$ contains lifts of the chosen tuple exactly when $JX=L$, in which case each entry has $|J\cap X|$ choices. The sum is independent of the tuple. Here $d(L)\le t$ since $L$ is a quotient of $K$. Failure to generate $L$ therefore has probability at most $37/90$.

If the lifts fail to generate $K$, they lie in a maximal subgroup $M$ with $MN=K$. Write $D=\Core_K(M)$. Since $D\cap N=1$, the two normal subgroups commute, and $D\le C_0$. When $D=C_0$ this failure is already accounted for in $L$. For $D<C_0$ consider the faithful primitive action of $H=K/D$ on the cosets of $M/D$. Put
\[
                 X_D=ND/D,\qquad Y_D=C_0/D=C_H(X_D).
\]
The centralizer identity holds because $[g,N]\le D$ implies $[g,N]\le D\cap N=1$. These commuting nontrivial normal subgroups are transitive, as their orbits form invariant partitions. Commuting transitive groups are regular, since a point stabilizer in either group fixes every point. Identify the points with $X_D$ acting by left translation. A permutation commuting with every left translation is a right translation, determined by the image of the identity. Thus $Y_D$ is the full right regular group and is isomorphic to $N$. Any nontrivial subgroup of $Y_D$ normal in $H$ is transitive and hence equals $Y_D$. Finally $X_D\cap Y_D=Z(X_D)=1$ and $[K:M]=|N|$.

\subsection{Where the extra kernels occur}

\begin{lemma}[Kernels from other minimal normal subgroups]\label{lem:cores}
Each kernel $D<C_0$ arising above is $C_{C_0}(N_i)$ for some $i>1$ with $N_i\cong N$. The number of such kernels is at most $t-1$ under the hypotheses of Proposition~\ref{prop:gen}.
\end{lemma}
\begin{proof}
Suppose first that $C_0\cap W\le D$. Let $R_j$ be the subgroup of $C_0$ fixing each simple factor in $N_1,\ldots,N_j$ setwise, with $R_0=C_0$. Each $R_j$ is normal in $K$, and $R_{j-1}/R_j$ embeds in the symmetric group on $k_j$ letters. The centralizer of $W$ in $K$ is trivial, as a nontrivial centralizer would contain a minimal normal subgroup in $Z(W)=1$. Hence
\[
          R_a/(C_0\cap W)\ \hookrightarrow\
                              \prod_{i=1}^a \Out(S_i)^{k_i}.
\]
In fact an element inducing inner automorphisms on every simple factor acts on $W$ as an element of $W$ and so belongs to $W$. By the Schreier theorem~\cite[Theorem~1.5.1]{Smith} the displayed product is soluble. The image of $R_a$ in $C_0/D$ is therefore soluble under our assumption $C_0\cap W\le D$. It is normal in $K/D$, so minimal normality of the nonabelian group $C_0/D\cong S^k$ forces this image to be trivial.

Let $j$ be the first index with $R_j\le D$. Minimal normality of $C_0/D$ in $K/D$ gives $R_{j-1}D=C_0$. Thus $s^k$ divides $k_j!$. For any prime $\ell\mid s$ the exponent of $\ell$ in this factorial satisfies
\[
                  k\le v_\ell(k_j!)\le (k_j-1)/(\ell-1)<k ,
\]
using $k_j\le k$. This contradiction explains the choice of the largest number of simple factors in~\eqref{eq:soc}.

Now $C_0\cap W=\prod_{i>1}N_i$ has nontrivial image in $C_0/D$. Some $N_i$ thus maps isomorphically onto $C_0/D$ by minimal normality on both sides. Then $[D,N_i]=1$, while $C_{C_0}(N_i)$ maps into $Z(C_0/D)=1$. This gives the claimed kernel. Lemma~\ref{lem:mult} counts at most $t$ minimal normal subgroups of this type, including $N$ itself.
\end{proof}

The next count follows from Liebeck, Pyber and Shalev~\cite[Proposition~4.5 and the proof of Corollary~4.6]{LPS} applied to $K/D$. We include the argument to exhibit the dependence on the number $k$ of simple factors.

\begin{lemma}[Diagonal subgroups for a fixed kernel]\label{lem:graphs}
For each such $D$ at most $|N|k|\Out(S)|$ maximal subgroups $M$ occur.
\end{lemma}
\begin{proof}
Fix $D$ and abbreviate $X_D,Y_D,M/D$ to $X,Y,B$. Since $H=XB=YB$ and both actions are regular, $B\cap XY$ has order $|X|$ and meets both factors trivially. It is the graph of an isomorphism $f:X\to Y$. This graph is normal in $B$ but cannot be normal in $H$ since $B$ is core-free. Maximality makes $B$ precisely the normalizer of the graph.

Write $c_X(h),c_Y(h)$ for conjugation on the two factors. For $h\in B$,
$f c_X(h)f^{-1}=c_Y(h)$. For arbitrary $h\in H$ this equality holds modulo inner automorphisms of $Y$, since $H=XB$ and $X$ centralizes $Y$. Fixing one choice $f_0$, we see that the class of $f_0^{-1}f$ in $\Out(X)$ centralizes the image of $H$ there. Each class has $|X|$ representatives.

The simple factors of $X$ are permuted transitively by $H$. In
$\Out(X)=\Out(S)^k\rtimes\mathfrak S_k$ the permutation projection of the centralizer thus has size at most $k$, because a commuting permutation is determined by its value at one point. A centralizing element of the base group is determined by its first coordinate. Conjugation by an element sending the first coordinate to the $j$th prescribes its $j$th coordinate. The centralizer has order at most $k|\Out(S)|$, as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gen}]
For a fixed generating tuple modulo $N$, the probability that all lifts lie in any one of these $M$ is $[K:M]^{-t}=|N|^{-t}$, by $MN=K$. The union bound and Lemmas~\ref{lem:cores} and~\ref{lem:graphs} give~\eqref{eq:prob} with its first inequality. There is no correction if $C_0=1$.

Every nonabelian finite simple group has order $s\ge60$. Use $|\Out(S)|\le(6/7)\log_2 s$ from \cite[Lemma~2.1]{MQR}. With $u=k(t-1)\ge1$ we have $u\le s^{u-1}$, so the correction is at most
\[
            \frac67\frac{u\log_2 s}{s^u}
         \le\frac67\frac{\log_2 60}{60}<\frac3{35}.
\]
Subtracting $3/35$ from $53/90$ gives $317/630$.
\end{proof}

\section{Proof of the sharp bound}\label{sec:proof}

\subsection{An abelian minimal normal subgroup}

Suppose $K$ is $t$-generated, $A<K$ is core-free and $N$ is an abelian minimal normal subgroup of $K$. Then $N$ is elementary abelian of order $s=\ell^e$ for some prime $\ell$. A subgroup $D<K$ with $DN=K$ meets $N$ trivially, since $D\cap N$ is normalized by both $D$ and $N$. Hence these proper supplements are precisely the complements to $N$. Each is maximal, since any larger proper supplement would have the same order.

Let $c$ be their number. Each generating tuple of $K/N$ has precisely one lift to each complement, and that lift generates the complement. This gives
\begin{equation}\label{eq:abelian}
                     P_{K,N}(t)=1-c/s^t\ \ge\ 1-1/\ell.
\end{equation}
Indeed, if a complement $D$ exists, the other complements, together with $D$, are the graphs of maps $z:D\to N$ satisfying $z(xy)=z(x)+xz(y)$ for the conjugation action, in additive notation. These maps form an $\F_\ell$-vector space. Thus $c$ is zero or a power of $\ell$, and $c<s^t$ since $K$ is $t$-generated.

\begin{lemma}[A complement bound for the induction]\label{lem:affine}
Let $K$ be $t$-generated, $t\ge2$, and let $N$ be an abelian minimal normal subgroup of order $s$ with $c$ complements. Suppose $A<K$ is core-free, $AN=K$ and every prime divisor of $|K|$ is at least a fixed prime $p$. Then
\begin{equation}\label{eq:aff}
                        s^t-2c\ \ge\ p^t-2,
\end{equation}
with equality precisely when $K=N$ has order $p$ and $A=1$.
\end{lemma}
\begin{proof}
Here $A$ is a complement. It acts irreducibly on $N$ by minimal normality, and faithfully since the kernel is normal in $K$ and lies in $A$. Consequently $C_K(N)=N$ and $N$ is the unique minimal normal subgroup. Every complement is core-free since it intersects $N$ trivially.

If $s=p$, the faithful group $A$ has order dividing $p-1$ and so is trivial. Then $c=1$. For $s>p$ it suffices to prove strict inequality at $t=2$, since $s^t-p^t$ increases with $t$. When $s$ is prime, $A$ has order prime to $\ell$ and $c\le s$. Indeed, averaging a map $z$ as above over $A$ gives $z(x)=v-xv$ with $v=|A|^{-1}\sum_{y\in A}z(y)$. Hence $s^2-p^2\ge2s-1>2c-2$.

For $s=4$, the faithful irreducible subgroup $A\le\mathrm{GL}_2(2)\cong S_3$ is $C_3$ or $S_3$. Its normal subgroup of order three has no nonzero fixed vector on $N$. By averaging on this subgroup and subtracting a map $x\mapsto v-xv$, we may suppose $z$ vanishes there. Comparing $z(yx)$ and $z(x(x^{-1}yx))$ for $y$ in that subgroup shows that $z(x)$ is fixed by it, hence zero. Thus $c\le4$ and the inequality is strict.

For the remaining prime powers $s=\ell^e$ with $e\ge2$ we have $s\ge8$. By the complement bound of Liebeck, Pyber and Shalev~\cite[Corollary~4.2]{LPS}, based on the cohomology theorem of Guralnick and Hoffman~\cite{GH}, $c\le s^{3/2}$. We have checked the required uniqueness and core-freeness above. Since $s\ge p^2$ and $s-2\sqrt{s}>1$ for $s\ge8$,
\[
                         s^2-2c\ge s(s-2\sqrt{s})>s\ge p^2 .
\]
This proves the lemma.
\end{proof}

\subsection{Induction with a fixed lower bound on primes}

Fix a prime $p$. Consider all pairs $(K,A)$ with $K$ a finite $t$-generated group whose prime divisors are at least $p$, with $A<K$, and with containment in $A$ identifiable at length $t$. We prove the bound and equality cases~\eqref{eq:main}--\eqref{eq:positive} for the coefficient at $K$ with $b=1/(p^t-1)$. Using a lower bound on primes allows us to keep $b$ fixed when passing to smaller groups.

For $t=1$ the group $K$ is cyclic. By Lemma~\ref{lem:pass} we may pass to $K/A$ of order $m=[K:A]$. The coefficient for the trivial target at the top is
\[
                         \bmu(m)/\varphi(m),
\]
where $\bmu$ is the number-theoretic M\"obius function, by~\eqref{eq:score} on the divisor lattice. Its absolute value is at most $1/(p-1)$. For a nonzero value $m$ must be square-free, and then $\varphi(m)=\prod_{q\mid m}(q-1)$, the product over primes. Equality in the bound requires $m=p$ and gives the negative sign.

Let $t\ge2$ and induct on $|K|$. If $\Core_K(A)\ne1$, apply Lemma~\ref{lem:pass} and the induction hypothesis in the quotient by this core. The index, normality of $A$ in $K$ and, in the normal case, the isomorphism type of $K/A$ are all preserved. We may therefore assume $A$ is core-free. Every nontrivial normal subgroup $N$ then satisfies $N\nleq A$. For all proper $t$-generated subgroups the required bounds follow from restriction and induction. We can apply~\eqref{eq:contract}.

\paragraph{No abelian minimal normal subgroup.}
By the odd order theorem~\cite{FT}, $K$ has even order and $p=2$. Use $N$ from Proposition~\ref{prop:gen}. If $AN<K$ then $r=0$ and $P>1/2$. Otherwise put $m=[K:A]$. The action on $K/A$ is faithful, so $m\ge5$ since $K$ is insoluble. If $C_K(N)=1$, then
\[
            (2^t-2)r < (2/5)^2 < 8/45\le 2P-1.
\]
If $C_K(N)\ne1$, it contains a nonabelian minimal normal subgroup of $K$ and hence has order at least $60$. Since $N$ is transitive on $K/A$, any element centralizing $N$ and fixing a point fixes all points. Thus each orbit of $C_K(N)$ has size $|C_K(N)|$, so $m\ge60$. Now
\[
             (2^t-2)r < (2/60)^2 < 2/315 < 2P-1 .
\]
In all cases~\eqref{eq:goal} holds strictly.

\paragraph{An abelian minimal normal subgroup.}
Choose such an $N$. If $AN=K$, then $r=s^{-t}$ and~\eqref{eq:goal} is precisely~\eqref{eq:aff}. The one case of equality has $K=C_p$, $A=1$ and $w(K)=-b$, directly by~\eqref{eq:tri}. If $AN<K$, then $r=0$ and~\eqref{eq:abelian} gives $P\ge1/2$. This completes the bound.

\paragraph{Equality when $N$ is abelian and $AN<K$.}
Here $|w(K)|=b$ requires $P=1/2$, so $\ell=p=2$. Every complement $D$ occurs with positive conditional probability, is $t$-generated, and is not contained in $A$ since $DN=K$. Equality in~\eqref{eq:contract} forces $|w(D)|=b$ for every complement. By induction $D\cap A$ is normal in $D$ with quotient elementary abelian of order two or four. This uses the fact that a subgroup of index two is normal. In particular $D^2[D,D]\le A$, where $D^2$ is generated by the squares. Every conjugate $D^g$ is again a complement. Thus $(D^2[D,D])^g=(D^g)^2[D^g,D^g]\le A$ for all $g\in K$, giving
\[
                             D^2[D,D]\le\Core_K(A)=1 .
\]
Thus $D$ is elementary abelian. Its action on the nontrivial elementary abelian $2$-group $N$ has a nonzero fixed vector by orbit counting. Irreducibility makes the action trivial and $|N|=2$. Hence $K=N\times D$ is elementary abelian, $A=1$, and $c=|\operatorname{Hom}(D,N)|=|D|$. Equation~\eqref{eq:abelian} now gives $|D|=2^{t-1}$. Inductive equality permits $|D|=2$, or $|D|=4$ only for $t=2$. The latter is incompatible with $|D|=2^{t-1}$. Thus $t=2$ and $K=C_2^2$, with $w(K)=2/6=1/3$ by~\eqref{eq:score}.

Conversely, any subgroup of index $p$ in a group with no prime divisor below $p$ is normal. Its coset action has transitive image of order dividing $p!$ with no prime divisor below $p$, hence of order $p$. Passing to this quotient gives $-b$. The normal Klein four quotient at $p=t=2$ gives $+b$ by the same calculation as above. This closes the induction in both directions.

\subsection{The optimal constant for the original pair}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Use $V,p$ from~\eqref{eq:prime}. Apply Lemma~\ref{lem:pass} first to $G/V$ and then to each $t$-generated image $KV/V$. Its prime divisors are at least $p$. The inverse image in $K$ of its intersection with $U/V$ is $K\cap U$. Thus all the assertions on coefficients transfer from the induction to $G$, including both equality cases.

Order the laws as in the statement and write $\Delta=P_t^\pi-P_t^{\pi'}$. Both parts $\Delta^+$ and $\Delta^-$ have mass $\|\Delta\|_{\TV}$. Therefore
\[
 \theta_U(\pi)-\theta_U(\pi')
 =\sum_x w(K(x))\Delta^+(x)-\sum_x w(K(x))\Delta^-(x)
 \le (1+b)\|\Delta\|_{\TV}.
\]
Equality holds exactly when the scores on the respective supports are $1$ and $-b$. By~\eqref{eq:main}--\eqref{eq:positive}, the score is one exactly on $U^t$, even when $b=1$, since the positive equality case outside $U$ requires $b=1/3$. This proves the stated support criterion.

In $G/V$ choose a subgroup of order $p$ by Cauchy's theorem. Some conjugate is not contained in $U/V$ by core-freeness. Let $H$ be its full preimage. Then
\begin{equation}\label{eq:extreme}
                V\le H,\qquad [H:V]=p,\qquad H\cap U=V .
\end{equation}
For hidden subgroups $V$ and $H$ the two target values are one and zero. The uniform laws on $V^t$ and $H^t$ have total variation distance $1-p^{-t}$. This attains~\eqref{eq:lip}.
\end{proof}

In fact the largest parameter difference at total variation distance at most $\varepsilon\in[0,1]$ is $\min\{1,(1+b)\varepsilon\}$. To attain it, keep the first law at $\delta_V$ and move the second along the segment from $\delta_V$ to $\delta_H$. The parameter gap and the observation distance both scale linearly along this segment.

\section{A binomial experiment with the same minimax risk}\label{sec:risk}

Keep the assumptions of Theorem~\ref{thm:main}. Write $\theta=\theta_U(\pi)$ and
\[
                         \lambda=1-p^{-t}=\frac1{1+b}.
\]
Suppose we see $n\ge1$ independent batches, each using a fresh hidden subgroup with law $\pi$. We compare experiments by randomization in the sense of Blackwell~\cite{Blackwell}. The forward map uses the mean-preserving binary randomization of Schlag~\cite[Proposition~1 and Corollary~1]{Schlag}. Its reverse need only reproduce the data on a subfamily. Here two specific subgroups realize that subfamily, including all the labels within a batch.

The constrained binomial problem has been studied by Marchand and MacGibbon~\cite{MM}. Its asymptotic minimax constant for the intervals used here follows from Braess and Dette~\cite[Theorems~3.1 and~3.2]{BD}. We include a short proof to cover the endpoint $\lambda=1/2$ explicitly.

\begin{theorem}[Exact reduction]\label{thm:risk}
Let $R_n$ be the infimum, over all estimators based on the $n$ batches, of the worst mean squared error for $\theta$ over all $\pi$. With the infimum on the right taken over functions $\delta:\{0,\ldots,n\}\to\R$, we have
\begin{equation}\label{eq:risk}
 R_n=\frac1{\lambda^2}\inf_{\delta}\sup_{0\le q\le\lambda}
               \E_{Y\sim\Bin(n,q)}(\delta(Y)-q)^2,\qquad
 \lim_{n\to\infty} nR_n=\frac1{4\lambda^2}.
\end{equation}
For the mean $\overline w_n$ of the $n$ scores and each $\theta\in[0,1]$,
\begin{equation}\label{eq:var}
 \sup_{\pi:\,\theta_U(\pi)=\theta}\Var_\pi(\overline w_n)
                           =\frac{(1-\theta)(\theta+b)}{n}.
\end{equation}
Among real-valued estimators unbiased for every mixing law, $\overline w_n$ has minimum variance at each $\pi$.
\end{theorem}
\begin{proof}
\emph{From tuples to a count.}
From a tuple $X$ produce a bit taking value one with probability $\lambda(1-w(K(X)))$. This lies in $[0,1]$ by~\eqref{eq:main}. Its marginal probability of one is $q=\lambda(1-\theta)$. Using independent randomizations, the sum of the bits has law $\Bin(n,q)$. Any rule for $q$ can therefore be used for $\theta=1-q/\lambda$. Averaging over the randomization cannot increase squared error.

\emph{From a count to tuples on a subfamily.}
Take $V,H$ as in~\eqref{eq:extreme} and restrict to the laws
\[
                          \pi_\theta=\theta\delta_V+(1-\theta)\delta_H.
\]
Let $\mathsf U(B)$ denote the uniform distribution on a finite nonempty set $B$. Since $|V|^t/|H|^t=p^{-t}$, the one-batch distribution is
\[
 P_t^{\pi_\theta}=(1-q)\mathsf U(V^t)+q\mathsf U(H^t\setminus V^t),
 \qquad q=\lambda(1-\theta).
\]
Given a binomial count $Y$, choose a uniform subset of $Y$ batch positions. At those positions draw independently from $\mathsf U(H^t\setminus V^t)$ and elsewhere from $\mathsf U(V^t)$. A particular subset of size $j$ has probability $q^j(1-q)^{n-j}$, so this procedure gives exactly the joint law on the subfamily, including at $q=0$. For any estimator $T$ of $\theta$ on the simulated tuples, the rule $\lambda(1-\E[T\mid Y])$ has risk for $q$ at most $\lambda^2$ times the risk of $T$. This gives the reverse inequality. No simulation of arbitrary mixing laws from the count is asserted.

\emph{Worst variance at a given mean.}
For a random variable $Z\in[-b,1]$ with mean $\theta$, taking expectations in $(1-Z)(Z+b)\ge0$ gives $\Var Z\le(1-\theta)(\theta+b)$. On the subfamily above the score is one on $V^t$. For $X\in H^t\setminus V^t$ we have $K(X)V=H$ and $[K(X):K(X)\cap U]=p$, so the score is $-b$ by~\eqref{eq:negative}. Thus equality in the Bhatia--Davis bound~\cite{Bhatia} holds for every $\theta$ on this subfamily. Independence of the batches gives~\eqref{eq:var}.

\emph{Minimum variance at each mixing law.}
Record the histogram of the $n$ generated subgroups, with one cell for each $t$-generated subgroup. Conditional on the histogram, the order of the cells is uniform among arrangements with these counts. Within each cell $K$, draw independently and uniformly from $\GG_t(K)$. These rules are independent of $\pi$ by the likelihood formula in Section~\ref{sec:main}. Averaging any unbiased rule over them gives an unbiased function of the histogram with no larger variance.

To see uniqueness, let $z$ be the vector of one-batch cell probabilities. For hidden subgroup $C$ the probability of cell $K$ is $h_t(K)\ind_{\{K\le C\}}/|C|^t$. Restricting the columns to $t$-generated $C$ gives a triangular matrix with positive diagonal when ordered by subgroup size. These columns are probability vectors, so their convex hull contains a relatively open subset of the probability simplex. The expectation of a histogram function $g$ is the homogeneous polynomial
\[
       \sum_{\sum_K m_K=n}g(m)\frac{n!}{\prod_K m_K!}\prod_K z_K^{m_K}.
\]
If it vanishes for every $\pi$, homogeneity extends its vanishing to an open cone, so each coefficient is zero. The difference between the averaged rule and $\overline w_n$ has this property. This proves the variance assertion.

\emph{Asymptotic risk.}
The rule $Y/n$ gives an upper bound of $1/(4n)$ for the binomial minimax risk. Choose rules $\delta_n$ within $n^{-2}$ of that infimum. Their means $m_n(q)$ converge uniformly to $q$ by the risk bound. On any fixed interval $[a,d]\subset(0,\lambda)$, the mean value theorem gives $q_n\in(a,d)$ with $m_n'(q_n)\to1$. Differentiating the binomial probabilities and applying Cauchy--Schwarz gives
\[
 m_n'(q)=\frac{\operatorname{Cov}_q(\delta_n(Y),Y)}{q(1-q)},
 \qquad n\Var_q(\delta_n(Y))\ge q(1-q)m_n'(q)^2 .
\]
Thus the lower limit of $n$ times the binomial minimax risk is at least $\min_{q\in[a,d]}q(1-q)$. Since $\lambda\ge1/2$, such intervals can be taken arbitrarily close to $1/2$, also when $1/2$ is the right endpoint. This proves the limit.
\end{proof}

\paragraph{What the labels contribute.}
Recording only the bits $\ind_{\{X_i\in U\}}$ can destroy identifiability. Take $G=S_3$, $U=1$ and $t=2$. Choose one subgroup of each order $1,2,3,6$, in that order. The two mixing laws
\[
                  (1,0,15,0)/16\qquad\text{and}\qquad (0,10,0,6)/16
\]
give the same first two moments of $1/|C|$, hence the same law of the two bits. The two moments are $3/8$ and $1/6$, but the containment probabilities are $1/16$ and zero. The labelled pairs identify the entire mixing law by Proposition~\ref{prop:inv}. The estimator in~\eqref{eq:score} is explicit given the subgroup lattice. The argument gives no efficiency guarantee for enumerating that lattice.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}